\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,geometry,hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}\newcommand{\E}{\mathbb E}\newcommand{\Prob}{\mathbb P}
\newcommand{\conv}{\operatorname{conv}}\newcommand{\pr}{\operatorname{proj}}
\title{A projection-shell comparison for ball intersections and ball hulls}
\author{Jiaren Lyu\\Santa Monica College}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Fix the circumradius of a compact set of centers in Euclidean space. At each distance from its circumcenter and in each codimension, a random affine flat hits its intersection of congruent balls no more frequently than the corresponding lens. The inequalities reverse for the ball hull and the spindle. Kubota integration gives sharp inequalities, with rigidity, for every nonconstant intrinsic volume, without symmetry assumptions. These imply Conjectures 5 and 10 in Bezdek's 2019 preprint. The contribution is the all-codimension flat-hitting comparison and its consequences; the proof adapts known spherical cap and ball-containment ideas by conditioning on the nearest point of an affine flat to the circumcenter.
\end{abstract}
\section{Results}
Write $B(p,r)$ for the closed Euclidean ball. Let $P\subset\R^d$ be nonempty and compact, $d\ge2$, and suppose its minimum enclosing ball is $B(0,R)$, where $0<R<r$. Define
\[
 K=P^r=\bigcap_{p\in P} B(p,r),\qquad
 J=(P^r)^r=\bigcap_{c:P\subset B(c,r)}B(c,r).
\]
Thus $J$ is the $r$-ball hull of $P$. For a fixed unit vector $v$, let $L=L_v=\{\pm Rv\}^r$ and $S=S_v=(\{\pm Rv\}^r)^r$. They are respectively the reference lens of inradius $r-R$ and spindle of circumradius $R$.

For $1\le k\le d$, sample $e$ uniformly on the unit sphere, and, conditionally on $e$, sample a rotation-invariant $(d-k)$-dimensional subspace $V$ of $e^\perp$. For $\rho\ge0$, write $F_\rho=\rho e+V$. Define $p_{k,\rho}(A)=\Prob(F_\rho\cap A\ne\varnothing)$.
\begin{theorem}\label{main}
For all $k$ and $\rho$ as above,
\[
 p_{k,\rho}(K)\le p_{k,\rho}(L),\qquad
 p_{k,\rho}(J)\ge p_{k,\rho}(S).
\]
Consequently $V_k(K)\le V_k(L)$ and $V_k(J)\ge V_k(S)$ for every $1\le k\le d$. Equality for any one such intrinsic volume, on either side, holds precisely when the corresponding body is congruent to its comparison body.
\end{theorem}
The inequalities for finite $P$ and $1\le k<d$ are exactly Bezdek's Conjectures 5 and 10 \cite{bez}. The volume comparisons and the corresponding point-hitting comparisons were already established there. Drach and Tatarko \cite{dt} proved both mean-width extremal theorems and the general lens comparison for bodies with inball symmetries; their introduction also records the known lens surface-area result. These results are not claimed as new here. The remaining conjectures are restated in the survey of Bezdek, L\'angi and Nasz\'odi \cite{survey}, Conjectures 3.12 and 3.15 (arXiv v2 numbering; 3.13 and 3.16 in v1). In related work on fixed-volume endpoint asymptotics, Badalov \cite{bad} uses a variance identity, balanced circumcontacts, inscribed-ball profiles, and the spindle as the one-dimensional disk-hull case. These overlap with the geometric ingredients of the argument below; we include the elementary containment calculation for completeness. The present contribution is the comparison of random affine-flat hitting probabilities at all fixed offsets and codimensions, yielding the unrestricted fixed-radius inequalities and equality characterizations.

\section{Contacts and integral geometry}
The contact directions $T=R^{-1}(P\cap\partial B(0,R))$ satisfy $0\in\conv T$. Indeed, otherwise strict separation provides a vector with uniformly positive inner product on $T$. By compactness of $P$, points sufficiently close to the enclosing sphere still have positive inner product uniformly; moving the center slightly in that direction reduces the maximum distance, a contradiction. Choose a finite distinct $X\subset T$ with $0\in\conv X$. Let $\lambda_u\ge0$ have sum one and $\sum_{u\in X}\lambda_u u=0$. Put $a=\sqrt{r^2-R^2}$. For any $b\in K$, averaging $|b-Ru|^2\le r^2$ gives
\begin{equation}\label{central}
 |b|^2\le a^2 .
\end{equation}
In particular $K\subset B(0,a)$, while $J$ contains $B(0,r-a)$; $K$ contains $B(0,r-R)$.

For a finite balanced set $Y$ (that is, $0\in\conv Y$) of unit vectors put $C_Y(e)=\max_{u\in Y}\langle e,u\rangle$. Write $C_0(e)=|\langle e,v\rangle|$.
\begin{lemma}[Spherical cap comparison; Bezdek, Lemma 13]\label{caps}
$C_Y$ takes values in $[0,1]$ and first-order stochastically dominates $C_0$. If $|Y|>2$, the comparison of tails is strict for every threshold strictly below and sufficiently close to one.
\end{lemma}
\begin{proof}
$C_Y\ge0$ by balancedness. Partition the sphere by nearest-point spherical Voronoi cells of $Y$, disregarding boundaries of measure zero. The cell at $u$ is contained in the hemisphere about $u$ and along each geodesic ray from $u$ occupies an initial interval $[0,b]$, $b\le\pi/2$. This follows from the homogeneous halfspace inequalities defining the cell. For $0\le\alpha\le\pi/2$ put $A(t)=\int_0^t\sin^{d-2}(s)\,ds$. We have $A(\min\{\alpha,b\})\ge A(\alpha) A(b)/A(\pi/2)$. Polar integration and summation therefore show that the union of the caps of radius $\alpha$ has at least the spherical fraction $A(\alpha)/A(\pi/2)$, equal to that for $\{\pm v\}$. This is the tail comparison at $\cos\alpha$. For positive sufficiently small $\alpha$ all caps are disjoint, and their number is $|Y|$, as against two.
\end{proof}
Below the point $u\in Y$ maximizing $\langle e,u\rangle$ is chosen measurably from the finite set, with $c=\langle e,u\rangle\ge0$. Write
\[
 u=c e+\sqrt{1-c^2}\,w,\qquad g=|\pr_V w|.
\]
When $c=1$, choose any unit $w\in e^\perp$. Conditional rotation invariance implies that the conditional law $\nu_{d,k}$ of $g$ is independent of $e$ and the chosen $u$: it is the distribution of the length of the projection of a fixed unit vector onto a uniform $(d-k)$-plane in $\R^{d-1}$. In particular $g=0$ for $k=d$, $g=1$ for $k=1$. Crucially, selecting $u$ uses only $e$, not $V$.

Equivalently one may sample a Haar $k$-plane $E$ first and a unit $e\in E$ uniformly, then set $V=E^\perp$; both constructions give the invariant probability on the same flag space. For the compact convex bodies in this note the origin lies in their interior. Since $F_\rho$ hits $A$ iff $\rho e\in\pr_E A$, spherical polar integration gives
\begin{equation}\label{kub}
 \E_E\operatorname{vol}_k(\pr_E A)
 = |\mathbb S^{k-1}|\int_0^\infty\rho^{k-1}p_{k,\rho}(A)\,d\rho.
\end{equation}
By the classical Kubota formula \cite{sch}, this is a strictly positive constant times $V_k(A)$ (including $E=\R^d$ for $k=d$).

\section{The lens}
Use $Y=-X$, so $-Ru\in P$. Then
\[
 K\subset D_u=B(0,a)\cap B(-Ru,r).
\]
For $x=\rho e+z$ with $z\in V$, membership in $D_u$ is equivalent to $|x|^2+2R\langle u,x\rangle_+\le a^2$, where $s_+=\max(0,s)$. The corresponding condition for $L_u$ replaces the positive part with the absolute value. If a point of $F_\rho\cap D_u$ has negative $\langle u,x\rangle$, continuously shorten $z$ toward zero until the inner product first reaches zero (the endpoint has inner product $\rho c\ge0$). The norm cannot increase. If the initial inner product is nonnegative the point already lies in $L_u$. Since $L_u\subset D_u$, we obtain
\[
 F_\rho\cap D_u\ne\varnothing\quad\Longleftrightarrow\quad F_\rho\cap L_u\ne\varnothing .
\]
For $\dim V>0$, fixing $|z|=\ell$ gives the minimum possible $\langle u,x\rangle=\rho c-\ell g\sqrt{1-c^2}$. Thus this common hitting indicator $H_L(\rho,c,g)$ equals the indicator of
\begin{equation}\label{lformula}
 \min_{\ell\ge0}\big\{\rho^2+\ell^2+
 2R(\rho c-\ell g\sqrt{1-c^2})_+\big\}\le a^2.
\end{equation}
This also holds for $V=\{0\}$: then $g=0$ and the displayed minimum is at zero. The minimum exists by coercivity. Every expression in braces is nondecreasing in $c\in[0,1]$; hence the hitting indicator is nonincreasing in $c$. Consequently,
\[
 p_{k,\rho}(K)\le\E H_L(\rho,C_{-X},g)
 \le\E H_L(\rho,C_0,g)=p_{k,\rho}(L).
\]
Here $g$ has the independent common law $\nu_{d,k}$; the final equality uses the sign of $v$ that faces $e$.

\section{The spindle}
For $0\le t\le R$ put $h(t)=r-\sqrt{a^2+t^2}$ and let $D_t(u)=B(tu,h(t))$. For each $u\in X$ and each $b\in K$,
\begin{align*}
 |b-tu|^2
 &=(1-t/R)|b|^2+(t/R)|b-Ru|^2-t(R-t)\\
 &\le (1-t/R)a^2+(t/R)r^2-t(R-t)=a^2+t^2.
\end{align*}
Thus $D_t(u)\subset B(b,r)$ by the triangle inequality, and
\[
 H_u:=\bigcup_{0\le t\le R}D_t(u)\subset J .
\]
For the comparison body we have the exact two-sided representation
\begin{equation}\label{envel}
 S_v=H_v\cup H_{-v}.
\end{equation}
We have proved inclusion of the right side. Conversely, write $x=zv+y\in S_v$ with $y\perp v$, $b=|y|$. The point $-ay/b$ is an admissible enclosing-ball center for $\{\pm Rv\}$; if $b=0$, use any perpendicular vector of norm $a$. Hence $z^2+(a+b)^2\le r^2$, particularly $|z|\le R$. Set $t=a|z|/(a+b)\le R$. Then
\[
 \sqrt{(|z|-t)^2+b^2}+\sqrt{a^2+t^2}
 =\sqrt{z^2+(a+b)^2}\le r.
\]
Thus $x$ belongs to the ball corresponding to $t$ with the appropriate sign, proving \eqref{envel}.

Now use $Y=X$. Because $\operatorname{dist}(tu,F_\rho)^2=(\rho-tc)^2+t^2(1-c^2)(1-g^2)$, the hitting indicator $H_S(\rho,c,g)$ for $H_u$ equals the indicator that some $0\le t\le R$ satisfies
\begin{equation}\label{sformula}
 (\rho-tc)^2+t^2(1-c^2)(1-g^2)\le h(t)^2 .
\end{equation}
For $c\ge0$ the $+u$ choice never has greater distance than $-u$ at the same $t$; hence this is exactly the hitting indicator for $S_u$ as well. If $c'>c\ge0$, a witness $t$ can be changed to $t'=tc/c'$. This leaves the first term unchanged, decreases the second (weakly), and increases the allowable radius (weakly), so the indicator is nondecreasing in $c$. We conclude that
\[
 p_{k,\rho}(J)\ge\E H_S(\rho,C_X,g)
 \ge\E H_S(\rho,C_0,g)=p_{k,\rho}(S).
\]
This and \eqref{kub} prove all inequalities.

\section{Rigidity}
At fixed $(c,g)$ let $q_L(c,g)$ and $q_S(c,g)$ denote the largest $\rho$ allowed in \eqref{lformula} and \eqref{sformula}. Since these are ray sections of projections of convex bodies containing zero, the permitted radii form closed initial intervals. (It suffices to consider $g$ in the support of $\nu_{d,k}$.) We show that near $c=1$ the nonincreasing lens radial function is strictly decreasing, and the nondecreasing spindle radial function is strictly increasing. This precludes equality in the stochastic comparison when $|X|>2$.

For the lens, $q_L\ge r-R$. Take $c$ so close to one that $(r-R)c>R(1-c^2)$. For $\rho\ge r-R$ put $b=g\sqrt{1-c^2}$. In \eqref{lformula} the minimizing $\ell$ is $Rb$: on the active branch it minimizes the quadratic, and $Rb^2<\rho c$; the inactive branch cannot lower the minimum. This includes $b=0$. Consequently
\[
 q_L=-Rc+\sqrt{a^2+R^2g^2+R^2(1-g^2)c^2}.
\]
Its derivative in $c$ is strictly negative: $R(1-g^2)c$ is strictly less than the square root because $a>0$ and $0\le1-g^2\le1$. For the spindle, $q_S(c,g)>h(0)$ whenever $c>0$: for small $t>0$ the largest radial point of the projected ball in \eqref{sformula} is
\[
 tc+\sqrt{h(t)^2-t^2(1-c^2)(1-g^2)}=h(0)+ct+O(t^2).
\]
Compactness gives a realizing $t$ at the maximal radius, and it must be positive. The replacement $t'=tc/c'$ for $c'>c>0$ strictly increases $h$, hence the old endpoint is now interior to the allowed interval. This gives $q_S(c',g)>q_S(c,g)$.

Integrated in $\rho$, the comparison indicators give $q_L(c,g)^k/k$ and $q_S(c,g)^k/k$. The functions obtained by averaging these in $g$ are monotone and strictly monotone on an interval $(1-\delta,1)$. By Lemma~\ref{caps}, if $|X|>2$ the two distributions have strictly ordered tails there. A monotone function strictly increasing there has strictly larger expectation under the dominant law; for a decreasing function the comparison reverses. For completeness, write the expectation difference as the integral of the tail difference against the (positive) Stieltjes measure of the increasing function. There are no atoms in the $C$-laws, since a level set is contained in finitely many spherical hyperplane sections. The positive integrand on an interval of positive Stieltjes mass gives strictness.

If $|X|=2$, it is an antipodal pair, so $K\subset L_u$ and $J\supset S_u$. All the bodies have interior. For nested full-dimensional compact convex bodies $A\subsetneq B$, a support direction strictly separates some point of $B$ from $A$. The strict support gap persists near that direction. A set of $k$-planes of positive Haar measure meets that neighborhood in its unit sphere (for $k=d$ the sole plane does). In each such projection the inclusion is proper, and the $k$-volumes strictly increase because both have interior. Kubota then gives $V_k(A)<V_k(B)$. Hence equality requires the body itself to be the comparison body, and congruence is plainly sufficient. This proves Theorem~\ref{main}.

\section{Intrinsic formulations and scope}
Under the standing hypotheses that $P$ is nonempty and compact with $0<R(P)<r$, the inradius of $P^r$ equals $r-R(P)$: a ball $B(x,s)$ is included precisely when $\max_{p\in P}|p-x|+s\le r$. For the hull, $\operatorname{crad}(J)=R(P)$: it contains $P$ and is contained in $B(0,R)$. For the latter fact, $B(0,R)$ is itself an intersection of radius-$r$ balls (take centers $-(r-R)w$, $|w|=1$), all containing $P$. In particular the statements apply to every nondegenerate $r$-ball body $A$ with the indicated interior radii: for the hull take $P=A$ and use $A^{rr}=A$ for an intersection of $r$-balls; for the lens use $P=A^r$, which is compact and has $P^r=A$. The identity follows directly from the definition: every point belongs to its double ball-dual, the dual reverses inclusion, and the triple dual equals the single dual. Thus no finite-polyhedron or approximation assumption is needed. No claims are made about a reverse isoperimetric inequality at fixed surface area, non-Euclidean curvature, stability, or formal verification.
 \paragraph{Research provenance.} The conjecture search was directed by Jiaren Lyu. OpenAI Astra 6.2 Extra High produced the proof and draft; separate AI agents conducted priority searches and an independent mathematical review. No human peer review or Lean formalization is claimed.\par\medskip
\paragraph{Review status.} An independent AI-agent mathematical review reported no substantive gap in the proposed proof and identified a scope clarification, now incorporated. A separate priority audit found no earlier unrestricted proof within the sources searched, including related work by Badalov. These are internal reviews, not human peer review, proof-kernel verification, or a guarantee of worldwide priority.

\end{document}